\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,array,float}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{16,65,116}
\usepackage[colorlinks=true,allcolors=linkblue]{hyperref}
\hypersetup{pdftitle={Rigidity of mixed-base Nahm sums at indices 13 and 31},
 pdfauthor={Cetin Hakimoglu-Brown},
 pdfsubject={Product supports and rational shifts in rank-two Nahm sums}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\HH}{\mathbb H}
\newcommand{\N}{\operatorname{N}}
\newcommand{\Tr}{\operatorname{Tr}}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\ord}{ord}
\newcommand{\Fp}{F^{(p)}}
\title[Rigidity of mixed-base Nahm sums]{Rigidity of mixed-base Nahm sums at indices 13 and 31}
\author{Cetin Hakimoglu-Brown}
\date{December 16, 2026}
\begin{document}
\begin{abstract}
We study finite sums of rank-two Nahm series with rational shifts,
denominator steps $(1,p)$ and quadratic part
$kr^2/2+prs+pks^2/2$, where $(p,k)=(13,4)$ or $(31,6)$.
We ask when such a sum can equal a reciprocal product on a symmetric
set of nonzero residue classes. For one or two summands we determine
the possible shifts at every modulus. No single summand is possible,
and two summands are possible only at index $13$, where three
sums remain up to an elementary series identity. The proof
combines a cubic unit equation with the first two logarithmic
corrections at $q=1$. The three corresponding product evaluations are
proved in a companion paper. With them the classification for one or
two summands is complete at every modulus. For any number of summands
and moduli that are powers of $p$, comparison of radial amplitudes
excludes every nonempty support at index $31$ and forces a full
inverse image of a cubic-residue coset at index $13$. Two further
results do not depend on the companion paper. For each of the three
evaluations the sum side and the product side have the same
first-order and second-order corrections in their radial expansions,
and an exact coefficient calculation recovers the support for two
summands at every modulus up to $6001$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

The three symmetric Kanade--Russell identities modulo nine express
reciprocal products as double sums with denominator steps $(1,3)$.
They were conjectured as partition identities by Kanade and Russell
\cite{KanadeRussell}, written as double sums by Kur\c{s}ung\"oz
\cite{KursungozKR}, and are now theorems of Mizuno \cite{MizunoKR}
and Xia \cite{Xia}. The next two forms in the cubic
classification of Corollary~\ref{cor:three} have steps $(1,13)$ and
$(1,31)$. The first leads to the identity
\begin{equation}\label{eq:opening}
 \sum_{r,s\geq0}
 \frac{q^{2r^2+13rs+26s^2}(1+q^{2r+13s+1})}
 {(q;q)_r(q^{13};q^{13})_s}
 =\frac{1}{(q,q^5,q^8,q^{12};q^{13})_\infty},
\end{equation}
which was proposed in \cite[Section~1.2]{FrickeCompanion} and
\cite[Conjecture~6.1]{DilogFricke} and is proved in
\cite{ThreeIdentities}.
Why do the four residues on the right form a multiplicative subgroup?
Which pairs of linear terms can occur on the left?
As noted in \cite[Section~3.4]{DilogFricke}, the leading exponential
growth fixes the number of residues but leaves fifteen symmetric
supports at modulus $13$, and it gives no information about the
linear terms. We show that further terms of the same asymptotic
expansion answer both questions. For one or two summands, the
multiplicative constant and the next two terms determine the linear
terms at every modulus. At moduli that are powers of $13$, the
multiplicative constant also determines the support up to a coset.

We use $(a;q)_n=\prod_{j=0}^{n-1}(1-aq^j)$, with the usual limiting
product for $n=\infty$, and $(a_1,\ldots,a_t;q)_n=\prod_i(a_i;q)_n$.
For $(p,k)=(13,4)$ or $(31,6)$ set
\begin{align}
 Q_p(r,s)&=\tfrac{k}{2}r^2+prs+\tfrac{pk}{2}s^2,\label{eq:Q}\\
 \Fp_{a,b}(q)&=\sum_{r,s\geq0}
 \frac{q^{Q_p(r,s)+ar+bs}}{(q;q)_r(q^p;q^p)_s}.\label{eq:Fdef}
\end{align}
We refer to the second denominator step $p$ as the index. In the
terminology of Mizuno \cite{Mizuno} these are Nahm sums for a
symmetrizable matrix with symmetrizer $\operatorname{diag}(1,p)$,
also called sums of index $(1,p)$. For an integer
$M>1$ and a nonempty subset $S$ of the nonzero classes modulo $M$, write
\[
 P_{M,S}(q)=\prod_{\substack{n\geq1\\ n\bmod M\in S}}(1-q^n)^{-1}.
\]
We ask when the identity
\begin{equation}\label{eq:identity}
 P_{M,S}(q)=\sum_{i=1}^{\ell} q^{c_i}\Fp_{a_i,b_i}(q),
 \qquad \ell\geq1,\qquad a_i,b_i,c_i\in\QQ,
\end{equation}
can hold. Each summand has coefficient one and both summation indices
range independently over all nonnegative integers. A common rational
power of $q$ can be absorbed into the $c_i$. We take $0<q<1$ in
\eqref{eq:identity}. The quadratic forms are positive definite, so the
series converge absolutely. With integral nonnegative exponents the
identities extend to $|q|<1$.

The cubic residues and their cosets modulo $13$ are
\begin{equation}\label{eq:cosets}
 C_0=\{\pm1,\pm5\},\qquad C_1=\{\pm2,\pm3\},\qquad C_2=\{\pm4,\pm6\}.
\end{equation}
Write $P_j=P_{13,C_j}$ and $F_{a,b}=F^{(13)}_{a,b}$. In particular,
\[
 P_0=\frac{1}{(q,q^5,q^8,q^{12};q^{13})_\infty},\quad
 P_1=\frac{1}{(q^2,q^3,q^{10},q^{11};q^{13})_\infty},\quad
 P_2=\frac{1}{(q^4,q^6,q^7,q^9;q^{13})_\infty}.
\]

\begin{theorem}[Shift rigidity at every modulus]\label{thm:all}
Let $M>1$ be any integer and suppose $S=-S$.
\begin{enumerate}
\item Neither index permits \eqref{eq:identity} with $\ell=1$.
At index $31$ there is also no such identity with $\ell=2$.
\item At index $13$, if \eqref{eq:identity} holds with $\ell=2$, then
up to interchange of the summands its right side is one of
\begin{equation}\label{eq:four}
 F_{0,0}+qF_{2,13},\qquad F_{-1,0}+q^5F_{6,26},\qquad
 F_{0,0}+q^6F_{7,26},\qquad F_{4,13}+q^4F_{6,26}.
\end{equation}
The first two of these agree identically.
\end{enumerate}
\end{theorem}
The theorem uses no bound on the modulus or on the shifts. By
Lemma~\ref{lem:symmetry} the symmetry hypothesis may be replaced by
the modularity hypothesis stated in Theorem~\ref{thm:support}.

The second result concerns the support of the product. It is
restricted to moduli that are powers of the index.

\begin{theorem}[Product supports at prime-power moduli]\label{thm:support}
Let $h\geq1$ be an integer, set $M=p^h$, and suppose $S=-S$.
\begin{enumerate}
 \item For $p=31$, \eqref{eq:identity} is impossible for every $\ell$.
 \item For $p=13$, if \eqref{eq:identity} holds, then $S$ is the full
 inverse image of one of $C_0,C_1,C_2$ under reduction modulo $13$.
 In particular $P_{M,S}=P_j$ for some $j$.
\end{enumerate}
The same conclusions hold if the symmetry hypothesis is replaced by
the assumption that some rational power of $q$ times $P_{M,S}$ is a
modular function of weight zero on a finite-index subgroup of
$\operatorname{SL}_2(\ZZ)$, with a multiplier of finite order allowed,
that is meromorphic at the cusps.
\end{theorem}
Theorem~\ref{thm:support} allows any number of summands. It gives no
information at moduli that are not powers of $p$. At composite moduli
further supports pass the leading amplitude test
(Appendix~\ref{app:composite}). For two summands the support is
nevertheless determined at every modulus
(Corollary~\ref{cor:classification}).

For the three products $P_j$ the expressions \eqref{eq:four} can be
assigned to the individual products.

\begin{theorem}[The three products]\label{thm:shifts}
For $p=13$ and $P_{M,S}=P_j$, no identity \eqref{eq:identity}
exists with $\ell=1$. For $\ell=2$, up to exchanging the summands,
the only possible expressions are those in the following table.
\[
\begin{array}{cc}
\toprule
\text{Product}&\text{Possible sum}\\\midrule
 P_0&F_{0,0}+qF_{2,13}\quad\text{or}\quad F_{-1,0}+q^5F_{6,26}\\
 P_1&F_{0,0}+q^6F_{7,26}\\
 P_2&F_{4,13}+q^4F_{6,26}\\\bottomrule
\end{array}
\]
The two expressions in the first row agree identically.
\end{theorem}
Theorem~\ref{thm:shifts} is the case $P_{M,S}=P_j$ of
Theorem~\ref{thm:all}, together with the assignment of the sums to the
products. We give a separate short proof in Section~\ref{sec:shifts}.
It uses only the leading amplitude, a unit equation in the cubic field
and the coefficients through degree six.

For $M=p^h$ the two-summand problem thus reduces
to the following three identities. The first appeared in
\cite[Section~1.2]{FrickeCompanion}, which also described its two
companions. All three were conjectured in
\cite[Conjecture~6.1]{DilogFricke}. They are proved in
\cite{ThreeIdentities}.
\begin{theorem}[{\cite{ThreeIdentities}}]\label{thm:products}
For $|q|<1$,
\begin{align}
 P_0&=F_{0,0}+qF_{2,13},\label{eq:conj0}\\
 P_1&=F_{0,0}+q^6F_{7,26},\label{eq:conj1}\\
 P_2&=F_{4,13}+q^4F_{6,26}.\label{eq:conj2}
\end{align}
\end{theorem}
Any two of these identities imply the third
(Proposition~\ref{prop:dependencies}).
Theorem~\ref{thm:products} is not used in the proofs of
Theorems~\ref{thm:all}, \ref{thm:support} and~\ref{thm:shifts}.
Combined with Theorem~\ref{thm:all}, it gives a complete answer for at
most two summands.
\begin{corollary}[Classification for at most two summands]\label{cor:classification}
Let $M>1$ be an integer and suppose $S=-S$. The identity
\eqref{eq:identity} holds with $\ell\leq2$ if and only if $p=13$,
$\ell=2$, the modulus $M$ is divisible by $13$, the set $S$ is the full
inverse image of $C_j$ under reduction modulo $13$ for some $j$, and
the right side is, up to interchange of the summands, a sum listed for
$P_j$ in Theorem~\ref{thm:shifts}.
\end{corollary}
Corollary~\ref{cor:classification} is proved in
Section~\ref{sec:classification}. By Lemma~\ref{lem:symmetry} the
symmetry hypothesis may again be replaced by the modularity hypothesis
of Theorem~\ref{thm:support}. The corollary is the only statement of
this paper that depends on \cite{ThreeIdentities}, and its proof does
not use the evaluation \eqref{eq:dilog}. Section~\ref{sec:evidence}
compares the radial expansions of the two sides of
\eqref{eq:conj0}--\eqref{eq:conj2} directly, and
Section~\ref{sec:finite} treats a finite coefficient calculation.

\subsection*{Relation to earlier work}
The asymptotic approach to the modularity of Nahm sums goes back to
Zagier \cite{ZagierDilog} and was developed in higher rank by Vlasenko
and Zwegers \cite{VlasenkoZwegers}. Kanade \cite{Kanade} used the
asymptotics of double sums to search for modular companions.
Mizuno \cite{Mizuno} proved a general asymptotic expansion for
symmetrizable Nahm sums and listed fourteen sets of candidates for
modular sums of rank two, with symmetrizers $(1,2)$, $(1,3)$ and
$(1,4)$. Four of these sets were justified there, and eight more were
proved modular by Wang and Wang \cite{WangWang}. Zudilin
\cite{Zudilin} explores the asymptotics of sum--product identities
and of their finite versions as a route to proofs.

The leading radial amplitude carries arithmetic
information. Calegari, Garoufalidis and Zagier \cite{CGZ} used the
leading terms at roots of unity, computed in
\cite{GaroufalidisZagier}, to prove that modularity of a Nahm sum
forces the associated element of the Bloch group to be torsion.
Mizuno \cite{Mizuno} extended this to symmetrizable matrices. We use
the expansion at $q\to1$ and compare its amplitude with an
explicit product of cyclotomic numbers.

For the two matrices in \eqref{eq:Q}, the classification in
\cite[Theorem~22.3 and Table~22.1]{DegreeThree} already rules out
individual modular sums with rational shifts. For the second matrix
see also \cite[Theorem~1.1]{T31A}. A sum of two such series
can satisfy modularity conditions even when neither summand does.
For the five individual series in Theorem~\ref{thm:products}, the
first radial corrections are all irrational. In the three combinations
their irrational parts cancel exactly
(Proposition~\ref{prop:first}).

The product space generated by $q^{-1/6}P_0$ and $q^{-1/6}P_1$ has a
two-dimensional Fricke transformation \cite{FrickeCompanion}.
The proof of Theorem~\ref{thm:shifts} computes the required amplitudes
directly in the cubic field, and Appendix~\ref{app:fricke} identifies
them with the entries of this transformation. The Fricke law concerns
the products alone. The equalities of Theorem~\ref{thm:products}
themselves are established in \cite{ThreeIdentities}.

\subsection*{New and recalled results}
The present paper continues \cite{DilogFricke}. The following list
separates the statements recalled from earlier preprints from those
proved here.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.52\textwidth}
                   >{\raggedright\arraybackslash}p{0.44\textwidth}@{}}
\toprule
Recalled & Source\\\midrule
Statement of the three identities (Theorem~\ref{thm:products})
 & \cite[Section~1.2]{FrickeCompanion},
   \cite[Conjecture~6.1]{DilogFricke}\\
Proof of the three identities
 & \cite{ThreeIdentities}\\
The evaluation \eqref{eq:dilog} and the rate $\Lambda$ at index $13$
 & \cite[Theorem~2.2]{DilogFricke}\\
Linear dependence of the three sums
 (Proposition~\ref{prop:dependencies})
 & \cite[Section~6]{DilogFricke}\\
Leading constants; Fricke matrix (Appendix~\ref{app:fricke})
 & \cite[Proposition~6.3]{DilogFricke},
   \cite[Theorem~1.1]{FrickeCompanion}\\
Agreement of sums and products through degree $800$
 & \cite[Section~6.1]{DilogFricke}\\
At modulus $31$ the support is not a coset of a subgroup
 & \cite{DilogFricke}\\
No single series is modular
 & \cite[Theorem~22.3]{DegreeThree}; index $31$:
   \cite[Theorem~1.1]{T31A}\\
The sieve of Corollary~\ref{cor:three}
 & \cite{DegreeThree}, \cite{CubicClassification},
   \cite[Theorem~5.1]{DilogFricke}\\
First radial correction of a single series
 & \cite[Appendix~B]{DilogFricke}; index $31$:
   \cite[Proposition~4.3]{T31A}\\
\midrule
Proved here & Location\\\midrule
Shifts of one or two summands at every modulus
 & Theorem~\ref{thm:all}, Section~\ref{sec:arbitrary}\\
Classification for at most two summands, given
 Theorem~\ref{thm:products}
 & Corollary~\ref{cor:classification}\\
Supports at moduli $13^h$, $31^h$; any number of summands
 & Theorem~\ref{thm:support}, Section~\ref{sec:support}\\
Unit-equation proof for the three products
 & Theorem~\ref{thm:shifts}, Section~\ref{sec:shifts}\\
Second radial correction of a single series
 & Appendix~\ref{app:quad-formula}\\
First two corrections agree in the three identities
 & Proposition~\ref{prop:first}\\
Only $F_{3,13}$ has a rational first correction at index $13$
 & Remark~\ref{rem:special}\\
Support bound $M\leq6001$, two summands, index $13$
 & Corollary~\ref{cor:finite}\\
Amplitude test at the composite moduli $26$ and $39$
 & Appendix~\ref{app:composite}\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Inputs}
Several statements below are quoted from unpublished preprints of the
author. We record exactly what the proofs of
Theorems~\ref{thm:all}, \ref{thm:support} and~\ref{thm:shifts} use.
Apart from standard facts they rest on the radial expansion of Mizuno
\cite[Section~2]{Mizuno}, through \eqref{eq:asym} and
Appendix~\ref{app:quad-formula}, and, for Theorem~\ref{thm:all} only,
on the classification of coinciding simplest cubic fields
\cite[Theorem~1.4]{Hoshi}, which is stated in
Section~\ref{sec:ratios}. One result from a preprint is used: the
dilogarithm evaluation \eqref{eq:dilog} of
\cite[Theorem~2.2]{DilogFricke}, which gives $\Lambda=2\pi^2/39$ at
index $13$. It enters through the density $|S|/M=4/13$, in the
second half of the proof of Lemma~\ref{lem:descent} and in
Section~\ref{sec:recover}, hence in Theorem~\ref{thm:support}(2), and
likewise in Corollary~\ref{cor:finite} and
Appendix~\ref{app:composite}. Otherwise it is used only to write the
leading term in the last display of Remark~\ref{rem:special}.
Theorem~\ref{thm:all}, Theorem~\ref{thm:support}(1) and
Theorem~\ref{thm:shifts} do not depend on it.
Corollary~\ref{cor:classification} combines Theorem~\ref{thm:all} with
Theorem~\ref{thm:products}, which is proved in the unpublished preprint
\cite{ThreeIdentities}. No other statement of this paper depends on
that preprint, and Corollary~\ref{cor:classification} does not depend
on \eqref{eq:dilog}.

No other preprint result is used in a proof of these theorems or of
the statements in Section~\ref{sec:evidence}. Where an earlier
statement is needed we prove it again: the period relations in
Section~\ref{sec:periods}, the dependence and the product relation in
Proposition~\ref{prop:dependencies}, the product expansion in
Lemma~\ref{lem:product}, and the exclusion of a single summand in
Remark~\ref{rem:special} and Section~\ref{sec:conditions}.
Corollary~\ref{cor:three}, which explains the choice of the two
quadratic forms, relies on the classifications in
\cite{DegreeThree,CubicClassification} and is not used afterwards.
Appendix~\ref{app:complements} quotes
\cite{FrickeCompanion,DilogFricke,T31A} for comparison only.

\subsection*{Method}
For the positive Nahm point $(x,y)$ the amplitude comparison takes the form
\[
 R=G\,U^2,\qquad
 G=\prod_{a\in S}(1-e^{2\pi i a/M}),\qquad
 U=\sum_i x^{a_i}y^{b_i/p}.
\]
The determinant factor $R$ belongs to $\QQ(x)$ and each term of $U$
is an algebraic unit.

For general $M$ and two summands, the norm of $R$ restricts the ratio
of the two terms of $U$ to four possibilities at each index. The first
two logarithmic corrections give polynomial equations for the shifts.
Taking resultants reduces these equations to the short list in
Table~\ref{tab:elim}.

At modulus $31^h$ the norm of $R$ is $19^4$,
whereas every factor of $G$ vanishes modulo a prime above $31$.
At modulus $13^h$ positivity forces each term of $U$ into the cubic
field. Ramification and the independence of cyclotomic logarithms
then determine $S$. For the three products $P_j$, a norm equation and
the coefficients through degree six suffice to determine the shifts.

\subsection*{Scope}
Theorems~\ref{thm:all}, \ref{thm:support} and~\ref{thm:shifts} give
necessary conditions. By themselves they do not show that an identity
of the form \eqref{eq:identity} exists. Existence is the content of
Theorem~\ref{thm:products}, and Corollary~\ref{cor:classification}
combines the two for at most two summands.
For three or more summands we have only the support classification in
Theorem~\ref{thm:support}, which is restricted to moduli that are
powers of $p$. At moduli $39$ and $26$ additional supports pass the
leading amplitude test (Appendix~\ref{app:composite}), and for general
multiples of $13$ the support question remains open.
Without Theorem~\ref{thm:products}, Lemma~\ref{lem:recover} reduces
support recovery for two summands at index $13$ and a fixed modulus $M$
to a comparison through degree $\lfloor M/2\rfloor$, and
Corollary~\ref{cor:finite} carries this out for $M\leq6001$.
At index $31$ the series
$F^{(31)}_{a,b}$ occur in a conjectural evaluation of a different kind
\cite{T31A}. A sum of four of them should equal a combination of
Rogers--Ramanujan functions whose cube is $q$ times the
McKay--Thompson series $T_{31A}$. That function is not a reciprocal
product (Appendix~\ref{app:T31A}).

\section{The three cubic matrices}\label{sec:sieve}

This section explains where the two forms in \eqref{eq:Q} come from.
Apart from the notation for the Nahm point, it is not used in the
proofs of the main theorems.

Let $D_m=\operatorname{diag}(1,m)$ for a positive integer $m$.
Let $A$ be a rational two-by-two matrix with $AD_m$ symmetric
positive definite. In the convention
of \cite{Mizuno} the exponent has quadratic part
$\tfrac12(r,s)AD_m(r,s)^T$, and the positive Nahm point satisfies
\[
 1-x=x^{A_{11}}y^{A_{12}},\qquad 1-y=x^{A_{21}}y^{A_{22}},
 \qquad 0<x,y<1.
\]
Positive real powers are understood throughout. The origin of the two
forms in \eqref{eq:Q} can be seen from the monomial equations
\[
 y=x^P(1-x)^H,\qquad 1-y=x^U(1-x)^V,\qquad PV-HU=-m.
\]
For $H\ne0$ solving for $1-x$ and substituting into the second equation
gives
\[
 A=\frac1H\begin{pmatrix}-P&1\\m&V\end{pmatrix},
 \qquad\det(AD_m)=-\frac{mU}{H}.
\]
The entries of $A$ are unique when $x$ and $1-x$ are multiplicatively
independent. Simultaneously complementing $x$ and $y$ replaces
an invertible $A$ by $A^{-1}$.

\begin{corollary}\label{cor:three}
Suppose $m>2$ is an integer, $x,y$ are multiplicatively independent,
$\QQ(x,y)$ is cyclic cubic and $x,1-x,y,1-y$ are units.
Require a positive cross term and an exponent that is integer-valued
on $\ZZ^2$ after adding a rational linear form. Then the possibilities
are the following, where $N$ denotes the field conductor.
\[
\begin{array}{ccccc}
\toprule
m & N & A & \tfrac12(r,s)AD_m(r,s)^T & 6\Lambda/\pi^2\\\midrule
3&9&\left(\begin{smallmatrix}2&1\\3&2\end{smallmatrix}\right)
 &r^2+3rs+3s^2&4/9\\[3pt]
13&13&\left(\begin{smallmatrix}4&1\\13&4\end{smallmatrix}\right)
 &2r^2+13rs+26s^2&4/13\\[3pt]
31&19&\left(\begin{smallmatrix}6&1\\31&6\end{smallmatrix}\right)
 &3r^2+31rs+93s^2&8/31\\\bottomrule
\end{array}
\]
Here $\Lambda$ is the radial exponential constant in \eqref{eq:lambda}.
\end{corollary}
\begin{proof}
In \cite[Theorem~22.3(a) and Table~22.1]{DegreeThree}, the conditions
$m>2$ and $A_{12}>0$ leave these three matrices and the conductor-seven
matrix $\tfrac13\left(\begin{smallmatrix}4&1\\13&4\end{smallmatrix}\right)$.
For a symmetric matrix $B$, the second and mixed forward differences
of $\tfrac12\mathbf n^TB\mathbf n$ recover its entries. Thus integrality
after a linear shift requires $B$ integral, and this suffices by
subtracting $\sum_i B_{ii}n_i/2$. The fourth matrix has
$(AD_m)_{12}=13/3$. The last column follows from \eqref{eq:lambda} and
\cite[Theorem~4.3, Table~1, rows 3, 5 and 8]{CubicClassification}.
\end{proof}

Equivalently, the three surviving monomial records in that table have
$(P,H,U,V)=(-k,1,1-k,k)$ for $k=2,4,6$. The second totally real
family in the integral monomial classification is excluded by
\cite[Corollary~5.7]{CubicClassification}.
The proofs of Theorems~\ref{thm:all}, \ref{thm:support}
and~\ref{thm:shifts} start
directly from \eqref{eq:Q} and require no classification of cubic points.
An earlier form of this sieve, restricted to ten cubic records, is
\cite[Theorem~5.1]{DilogFricke}.

For $m=3$ the linear terms $0$, $r+3s$ and $2r+3s$ give the three
proved Kanade--Russell products with supports
$\{\pm1,\pm3\}$, $\{\pm2,\pm3\}$ and $\{\pm4,\pm3\}$ modulo $9$,
respectively \cite{MizunoKR,Xia}. All three matrices have the form
$\left(\begin{smallmatrix}k&1\\m&k\end{smallmatrix}\right)$ with
$m=k^2-k+1$. In the last two rows the denominator of the reduced
density equals $m$. Thus the smallest compatible product moduli for
these rows are $13$ and $31$.

\begin{remark}\label{rem:dependent}
The independence hypothesis explains why the monomial equations
can determine a matrix. Without it they need not. At $m=2$ a
one-parameter family of matrices shares the Nahm point
$(\eta,\eta^2)$, where $\eta\in(0,1)$ satisfies $\eta^3+\eta^2=1$
\cite[Proposition~7.1]{DilogFricke}.
\end{remark}

\section{Radial amplitudes}\label{sec:radial-action}

\subsection{The Nahm point}
Write $D=D_p$, $A=\left(\begin{smallmatrix}k&1\\p&k\end{smallmatrix}\right)$.
Since $p=k^2-k+1$, the determinant of $AD$ is $p(k-1)>0$.
Let $x$ denote the root in $(0,1)$ of $f_p$ and put $y=(1-x)/x^k$, where
\[
 f_{13}(X)=X^3-4X^2+X+1,\qquad f_{31}(X)=X^3-5X^2+2X+1.
\]
Both cubics are irreducible by the rational root test. The signs at
$-1,0,1$ and at positive infinity give one root in each of $(-1,0)$,
$(0,1)$ and $(1,\infty)$. Put $K_p=\QQ(x)$.

\begin{lemma}\label{lem:saddle}
The numbers $x,y$ lie in $(0,1)$ and satisfy
\begin{equation}\label{eq:complements}
 1-x=x^k y,\qquad 1-y=x^p y^k.
\end{equation}
All four numbers $x,1-x,y,1-y$ are units in $K_p$, and $x,y$ are
multiplicatively independent.
\end{lemma}
\begin{proof}
In both cases direct multiplication gives
\[
 X^k+X-1-X(1-X)^k=-(X^2-X+1)^{k/2-1} f_p(X).
\]
Dividing the resulting equality at $x$ by $x^k$ gives
$1-y=x^{1-k}(1-x)^k=x^py^k>0$. The values of $f_p$ at $0$ and $1$
show that $x$ and $1-x$ are units. The same follows for $y$ and $1-y$
by their monomial expressions. If $x^a(1-x)^b=1$ with nonzero
integer exponents, the distinguished embedding requires $a,b$ to
have opposite signs. At the root in $(-1,0)$, taking absolute values
requires the same sign. Thus $x$ and $1-x$ are independent, and so
are $x$ and $y$.
\end{proof}

\subsection{The leading term}
Use the real Rogers dilogarithm
$L(z)=\Li_2(z)+\frac12\log z\log(1-z)$ for $0<z<1$, with
$L(1)=\pi^2/6$. In the notation of Section~\ref{sec:sieve} the
exponential constant for denominator steps $(1,m)$ is
\begin{equation}\label{eq:lambda}
 \Lambda=L(1)-L(x)+\frac{L(1)-L(y)}{m}.
\end{equation}
For $m=p$ define
\begin{equation}\label{eq:det}
 R_p=(k(1-x)+x)(k(1-y)+y)-p(1-x)(1-y).
\end{equation}
The radial expansion of Mizuno \cite[Section~2, at $\alpha=0$]{Mizuno}
gives, as $\varepsilon\downarrow0$,
\begin{equation}\label{eq:asym}
 q^c\Fp_{a,b}(q)
 =e^{\Lambda/\varepsilon}\frac{x^ay^{b/p}}{\sqrt{R_p}}
 \bigl(1+O(\varepsilon)\bigr),\qquad q=e^{-\varepsilon}.
\end{equation}
To see the normalization, let $d=(1,m)$, $D_m=\operatorname{diag}(d)$
and set $z_i=e^{-t_i}$. Under the scaling
$n_i\sim t_i/(d_i\varepsilon)$ the action is
\[
 \mathcal S(\mathbf t)=\sum_{i=1}^2
 \frac{\pi^2/6-\Li_2(e^{-t_i})}{d_i}
 -\frac12\mathbf t^T D_m^{-1} A\mathbf t .
\]
Here $A$ in the general action is as in Section~\ref{sec:sieve}.
The stationary equations are $\log(1-z_i)=-(A\mathbf t)_i$.
At their solution $(z_1,z_2)=(x,y)$ the action equals \eqref{eq:lambda}.
The negative Hessian is $D_m^{-1}(A+\Xi)$ with
$\Xi=\operatorname{diag}(x/(1-x),y/(1-y))$. In particular,
for the matrices \eqref{eq:Q},
$(1-x)(1-y)\det(A+\Xi)=R_p>0$.
The factors $x^ay^{b/p}$ in \eqref{eq:asym} arise from the linear
terms, while $q^c$ tends to one.

Reduction modulo $f_p$ gives the following data. The last column
is the resultant of $f_p(X)$ and the representative of $R_p$ in
the preceding column.
\begin{equation}\label{eq:reductions}
\begin{array}{cccc}
\toprule
 p&y&R_p&\N_{K_p/\QQ}(R_p)\\\midrule
13&15x^2-66x+41&39x^2-169x+104&13^3\\
31&469x^2-2479x+1646&1273x^2-6726x+4465&19^4\\\bottomrule
\end{array}
\end{equation}

For $p=13$ write $(x,y)=(\rho,\sigma)$ and $K=K_{13}$.
The evaluation
\begin{equation}\label{eq:dilog}
 13L(\rho)+L(\sigma)=5\pi^2/3
\end{equation}
is \cite[Theorem~2.2]{DilogFricke}. It is proved there by an explicit
combination of fourteen five-term relations and eight reflections
with arguments in $K\cap(0,1)$ \cite[Appendix~A]{DilogFricke}. It is
also row 5 of \cite[Theorem~4.3]{CubicClassification}.
In particular $\Lambda=2\pi^2/39$ for $p=13$.
The prime-power exclusion at $31$ needs only the last norm in \eqref{eq:reductions}.
The evaluation \eqref{eq:dilog} is used only through the resulting
density $|S|/M=4/13$ in Proposition~\ref{prop:amplitude}. The
Introduction lists the statements that depend on it.

\subsection{The product amplitude}
Put $\zeta_M=e^{2\pi i/M}$ and
\[
 G_M(S)=\prod_{a\in S}(1-\zeta_M^a),\qquad
 u_i=x^{a_i}y^{b_i/p},\qquad U=\sum_{i=1}^{\ell}u_i.
\]
When $S=-S$, the product $G_M(S)$ is positive.
\begin{proposition}\label{prop:amplitude}
Suppose \eqref{eq:identity} holds with $S=-S$. Then all shifts
$a_i,b_i,c_i$ are integers, each $u_i$ is an algebraic unit, and
\begin{equation}\label{eq:amplitudeeq}
 \frac{|S|}{M}=\frac{6\Lambda}{\pi^2},\qquad R_p=G_M(S)U^2.
\end{equation}
\end{proposition}
\begin{proof}
Pass to a common denominator for the rational powers of $q$.
The right side of \eqref{eq:identity} is a convergent Laurent series
in that root of $q$ with nonnegative integer coefficients.
The product has only integral powers, so every exponent appearing
on the right is integral. Taking the constant terms of the reciprocal
denominators at $(r,s)=(0,0),(1,0),(0,1)$ gives the integrality of
$c_i$, $c_i+k/2+a_i$ and $c_i+pk/2+b_i$. Since $k$ is even, this
proves the assertion on shifts. Now $u_i^p=x^{pa_i}y^{b_i}$
is a unit by Lemma~\ref{lem:saddle}, hence so is $u_i$ in the field
it generates over $K_p$.

For $t=M\varepsilon$ and $0<z<1$, the $q$-gamma limit
\cite[5.18.4 and 5.18.10]{DLMF} and the eta transformation give
\[
 (e^{-tz};e^{-t})_\infty^{-1}\sim
 \frac{\Gamma(z)}{\sqrt{2\pi}}t^{z-1/2}e^{\pi^2/(6t)} .
\]
Pair $z=a/M$ with $1-z$. The powers of $t$ cancel and the reflection
formula gives the constant $1/(2\sin(\pi a/M))$ for the pair.
A self-opposite class $M/2$, if present, gives $1/\sqrt2$.
Consequently
\[
 P_{M,S}(e^{-\varepsilon})\sim G_M(S)^{-1/2}
 \exp\left(\frac{|S|\pi^2}{6M\varepsilon}\right).
\]
All the leading terms in \eqref{eq:asym} are positive. Equating the
exponential rates and then the constants gives \eqref{eq:amplitudeeq}.
\end{proof}

\begin{lemma}\label{lem:symmetry}
Suppose that for some $\kappa\in\QQ$ the function $q^\kappa P_{M,S}$
of $\tau$, $q=e^{2\pi i\tau}$, is a modular function of weight zero on
a finite-index subgroup of $\operatorname{SL}_2(\ZZ)$, possibly with a
multiplier of finite order, and is meromorphic at the cusps.
Then $S=-S$.
\end{lemma}
\begin{proof}
Use representatives $1\leq a<M$. Expanding the logarithm and
integrating termwise for $\Re s>1$ gives
\[
 \int_0^\infty \log P_{M,S}(e^{-\varepsilon})
      \varepsilon^{s-1}\,d\varepsilon
 =\Gamma(s)\zeta(s+1)M^{-s}\sum_{a\in S}\zeta(s,a/M),
\]
where $\zeta(s,z)$ is the Hurwitz zeta function. Put
$\tau=i\varepsilon/(2\pi)$. At the cusp zero the function
$q^\kappa P_{M,S}$ has an expansion in a fractional power of
$e^{-4\pi^2/\varepsilon}$ with finitely many negative exponents. Hence
$\log P_{M,S}(e^{-\varepsilon})=
 A/\varepsilon+B+\kappa\varepsilon+O(e^{-\delta/\varepsilon})$
for some constants $A,B$ and some $\delta>0$. Splitting the integral at $1$ shows that its
continuation has at most a simple pole at zero and is regular at
$-2n$ for every $n\geq1$. At zero $\Gamma(s)\zeta(s+1)$ has a double
pole, and at $-2n$ it has a simple pole since $\zeta(1-2n)\ne0$.
The values $\zeta(-j,z)=-B_{j+1}(z)/(j+1)$ therefore give
$\sum_{a\in S}B_{2n+1}(a/M)=0$ for all $n\geq0$. Thus the generating
function $\sum_{a\in S}te^{at/M}/(e^t-1)$ is even. Replacing $t$ by
$-t$ and comparing the exponentials proves the claim.
\end{proof}

For later use we record the complete expansion of a symmetric
product. It sharpens the leading term used in the proof of
Proposition~\ref{prop:amplitude}.
\begin{lemma}[Expansion of a symmetric product]\label{lem:product}
Suppose $S=-S$ and use representatives $1\leq a<M$. Then there is
$\delta>0$ such that, as $\varepsilon\downarrow0$,
\begin{equation}\label{eq:productexp}
 \log P_{M,S}(e^{-\varepsilon})
 =\frac{|S|\pi^2}{6M\varepsilon}-\frac12\log G_M(S)
 -\frac M4\sum_{a\in S}B_2\Bigl(\frac aM\Bigr)\,\varepsilon
 +O\bigl(e^{-\delta/\varepsilon}\bigr),
\end{equation}
where $B_2(z)=z^2-z+\tfrac16$. In particular the coefficient of
$\varepsilon$ is rational and there are no further power corrections.
\end{lemma}
\begin{proof}
Put $t=M\varepsilon$ and let $0<z<1$. The Jacobi triple product and
completion of the square give
\[
 (e^{-tz},e^{-t(1-z)},e^{-t};e^{-t})_\infty
 =\sum_{n\in\ZZ}(-1)^ne^{-t(n(n-1)/2+nz)}
 =e^{t(z-1/2)^2/2}\sum_{n\in\ZZ}(-1)^ne^{-t(n+z-1/2)^2/2}.
\]
By Poisson summation the last sum equals
\[
 \sqrt{\frac{2\pi}{t}}\sum_{m\in\ZZ}
 e^{2\pi i(m-1/2)(z-1/2)}e^{-2\pi^2(m-1/2)^2/t}
 =\sqrt{\frac{2\pi}{t}}\,e^{-\pi^2/(2t)}
 \bigl(2\sin\pi z+O(e^{-4\pi^2/t})\bigr),
\]
where the main term comes from $m=0$ and $m=1$. The eta transformation
gives
$(e^{-t};e^{-t})_\infty=\sqrt{2\pi/t}\,e^{t/24-\pi^2/(6t)}
(1+O(e^{-4\pi^2/t}))$. Since $(z-\tfrac12)^2-\tfrac1{12}=B_2(z)$,
division yields
\[
 -\log\,(e^{-tz},e^{-t(1-z)};e^{-t})_\infty
 =\frac{\pi^2}{3t}-\log(2\sin\pi z)-\frac t2B_2(z)
 +O(e^{-4\pi^2/t}).
\]
For a pair of classes $\pm a$ in $S$ with $2a\ne M$, the left side at
$z=a/M$ is the contribution of the pair to
$\log P_{M,S}(e^{-\varepsilon})$. Here
$(2\sin\pi z)^2=(1-\zeta_M^a)(1-\zeta_M^{-a})$ and $B_2(z)=B_2(1-z)$.
If $M/2\in S$, the contribution of this class is
$-\log\,(e^{-t/2};e^{-t})_\infty$, and
$(e^{-t/2};e^{-t})_\infty
=(e^{-t/2};e^{-t/2})_\infty/(e^{-t};e^{-t})_\infty$.
The eta transformation gives $\pi^2/(6t)-\tfrac12\log2+t/48$ up to an
exponentially small error, in agreement with $1-\zeta_M^{M/2}=2$ and
$B_2(1/2)=-1/12$. Summation over $S$ gives \eqref{eq:productexp}.
\end{proof}

\section{Proof of the support theorem}\label{sec:support}

By Lemma~\ref{lem:symmetry} it suffices to treat symmetric $S$.
For $p=31$, work at a prime above $31$ in a number field containing
the quantities in \eqref{eq:amplitudeeq}. Every root of unity of
$31$-power order reduces to $1$. As $S$ is nonempty, $G_M(S)$ has
positive valuation for $M=31^h$. The sum $U$ is integral, whereas
$R_{31}$ is a unit at this prime by \eqref{eq:reductions}.
This contradicts $R_{31}=G_M(S)U^2$. More generally, the same argument
works at any modulus if even one supported class has nontrivial
$31$-power additive order.

Theorem~\ref{thm:support}(1) leaves open the possibility of modular
combinations of the series $F^{(31)}_{a,b}$ that are not reciprocal
products. Appendix~\ref{app:T31A} recalls the conjectural example of
\cite{T31A}.

\subsection{The cubic field at index 13}\label{sec:periods}
Let $p=13$, $M=13^h$ and set
\[
 \eta_j=\sum_{a\in C_j}\zeta_{13}^a\quad (j\in\ZZ/3\ZZ).
\]
The period relations \cite[Lemma~3.1]{FrickeCompanion} may be obtained
by counting pairwise sums in \eqref{eq:cosets}. In fact
$\eta_0+\eta_1+\eta_2=-1$ and
$\eta_j^2=4+\eta_{j+1}+2\eta_{j-1}$.
Writing $e=\eta_0$ gives
\begin{equation}\label{eq:periodpoly}
 \eta_1=2-2e-e^2,\qquad \eta_2=-3+e+e^2,\qquad
 e^3+e^2-4e+1=0.
\end{equation}
For the last identity use $\eta_0\eta_1=\eta_0+2\eta_1+\eta_2$.
Since $e=2(\cos(2\pi/13)-\cos(3\pi/13))$ lies between $0$ and
$2\pi/13$, substitution gives $\rho=1-e$. Hence $K=\QQ(\rho)$ is
the fixed field of $C_0$ in $\QQ(\zeta_{13})$. It is cyclic cubic,
totally ramified at $13$, and contained in $E=\QQ(\zeta_M)^+$.

\begin{lemma}\label{lem:descent}
Under the hypotheses of Theorem~\ref{thm:support} at index $13$,
each $u_i$ belongs to $K$. Moreover $G_M(S)\in K$ and all elements
of $S$ are prime to $13$.
\end{lemma}
\begin{proof}
Write $G=G_M(S)$. By symmetry, $G\in E$, so $U^2=R_{13}/G\in E$.
Under any embedding of $E(u_1,\ldots,u_\ell)$ over $E$, each
$u_i$ is multiplied by a thirteenth root of unity because $u_i^{13}\in K$.
The sum maps to $\pm U$. Equality in the triangle inequality, together
with $u_i>0$, forces all these roots of unity to be the same.
Only $+1$ is possible, so every $u_i\in E$. The field $E$ is totally
real. All conjugates of $u_i$ over $K$ are therefore real roots of
$X^{13}-u_i^{13}$, which has only one real root. This proves
$u_i\in K$ and hence $G\in K$.

Normalize the valuation by $v(13)=1$. Total ramification and
\eqref{eq:reductions} give $v(R_{13})=1$ and $v(G)\in\frac13\ZZ$.
Since $U$ is integral, $0<v(G)\leq1$. On the other hand, the first
equality in \eqref{eq:amplitudeeq} gives $|S|=4\cdot13^{h-1}$. For
$1\leq a<M$ we have
$v(1-\zeta_M^a)=13^{\ord_{13}a}/(12\cdot13^{h-1})$,
by total ramification and $\Phi_{13^j}(1)=13$ for $j\geq1$. Consequently
\[
 12\cdot13^{h-1}v(G)=\sum_{a\in S}13^{\ord_{13}a}
 \equiv |S|\equiv 4\pmod{12}.
\]
Of $1/3,2/3,1$, only $1/3$ satisfies this congruence. Thus the sum
equals $|S|$, forcing every summand to equal one.
\end{proof}

\subsection{Recovering the support from the product}\label{sec:recover}
Let $B=(\ZZ/M\ZZ)^\times$. On the space of even complex functions
on $B$ consider the linear map
\[
 (\mathcal T c)(b)=\sum_{a\in B}c(a)\log|1-\zeta_M^{ab}|.
\]
This map is injective. Indeed, an even character $\chi$ maps to
$\overline\chi$ times the constant $(\mathcal T\chi)(1)$.
For the principal character this is $\log\Phi_M(1)=\log13$.
If $\chi$ has conductor $d=13^j>1$, let $\chi_*$ be the primitive
character modulo $d$ inducing it. Multiplying over lifts of each unit
$r\bmod d$ gives
$\prod_{a\in B,\ a\equiv r\bmod d}(1-\zeta_M^a)=1-\zeta_d^r$.
It follows that
\[
 (\mathcal T\chi)(1)
 =\sum_{r\in(\ZZ/d\ZZ)^\times}\chi_*(r)\log|1-\zeta_d^r|
 =-\tau(\chi_*)L(1,\overline{\chi_*})\ne0 .
\]
For the second equality, expand $\log|1-t\zeta_d^r|$ for $0<t<1$,
use evenness and the primitive Gauss sum formula, and let $t\uparrow1$.
Nonvanishing follows from $|\tau(\chi_*)|=\sqrt d$ and Dirichlet's
nonvanishing theorem \cite{Davenport}. The even characters form a basis.

The subgroup $H\subset B$ fixing $K$ is the inverse image of $C_0$
under reduction modulo $13$. For $b\in H$, Lemma~\ref{lem:descent}
implies $G_M(bS)=G_M(S)$. Apply every cyclotomic conjugation and
take logarithms of absolute values. We obtain
$\mathcal T(\mathbf1_{bS}-\mathbf1_S)=0$, whence $bS=S$.
As $S\subset B$ and $|H|=4\cdot13^{h-1}=|S|$, the support is a single
coset of $H$. This proves Theorem~\ref{thm:support}.

\begin{remark}[A direct check at modulus $13$]\label{rem:shortcut}
For $h=1$ write $S=\{\pm a,\pm b\}$. Map $\ZZ[\zeta_{13}]$ to
$\mathbb F_{13}[T]/(T^7)$ by sending $\zeta_{13}$ to the degree-six
truncation of $e^T$. This is well defined because $\Phi_{13}(X)$
reduces to $(X-1)^{12}$. The image of $G_{13}(S)$ is
\[
 a^2b^2T^4\left(1+\frac{a^2+b^2}{12}T^2\right).
\]
The automorphism $\zeta_{13}\mapsto\zeta_{13}^5$ fixes $K$ and acts by
$T\mapsto5T$. Since $5^6=-1$ in $\mathbb F_{13}$, invariance forces
$a^2+b^2=0$, so $b=\pm5a$.
\end{remark}

\begin{remark}[Composite moduli]\label{rem:composite}
Proposition~\ref{prop:amplitude} and the first paragraph of the proof
of Lemma~\ref{lem:descent} apply to every modulus divisible by $13$.
The rest of the argument uses that every nonzero class modulo $13^h$
has $13$-power order, and its conclusions can fail at composite
moduli. Appendix~\ref{app:composite} gives examples at
$M=39$ and $M=26$ in which further supports pass the amplitude test.
\end{remark}

\section{The two-summand problem}\label{sec:shifts}

\subsection{Three amplitudes in the cubic field}
We may now take $M=13$ and $S=C_j$ in \eqref{eq:identity}.
Put $G_j=G_{13}(C_j)$ and $T_j=\sqrt{R_{13}/G_j}$, taking the
positive square root. By Proposition~\ref{prop:amplitude} and
Lemma~\ref{lem:descent}, every proposed representation of $P_j$ gives
\begin{equation}\label{eq:unitsum}
 u_1+\cdots+u_\ell=T_j,\qquad
 u_i=\rho^{a_i}\sigma^{b_i/13}\in\mathcal O_K^\times,\qquad u_i>0.
\end{equation}
The positivity is at the distinguished embedding.

\begin{proposition}\label{prop:targets}
Write $u=\rho^2\sigma$ and $v=\rho^7\sigma^2$. Then
\begin{equation}\label{eq:T}
\begin{array}{cccc}
\toprule
 j&T_j&\text{Representative in }K&\N_{K/\QQ}(T_j)\\\midrule
 0&1+u&2\rho^2-9\rho+7&13\\
 1&1+v&-\rho^2+5\rho-2&-13\\
 2&\rho^4\sigma(1+u)&3\rho^2-14\rho+9&-13\\\bottomrule
\end{array}
\end{equation}
In particular $T_1=\rho T_0$ and $T_2=(1-\rho)T_0$.
\end{proposition}
\begin{proof}
Expanding the factors for the two opposite pairs in $C_j$ yields
$G_j=4-2\eta_j+\eta_{j-1}$ with subscripts modulo three.
By \eqref{eq:periodpoly} these are
\[
 G_0=\rho^2-\rho+1,\qquad
 G_1=2\rho^2-9\rho+7,\qquad
 G_2=-3\rho^2+10\rho+5.
\]
Using $\rho^3=4\rho^2-\rho-1$ and
$\sigma=15\rho^2-66\rho+41$ gives
$G_0(1+u)^2=R_{13}$, $\rho^2G_1=G_0$ and
$(1-\rho)^2G_2=G_0$. Also $\rho(1+u)=1+v$ and $\rho^4\sigma=1-\rho$.
These identities determine the positive square roots. Finally
$T_0=G_1$ has norm $G_0G_1G_2=\Phi_{13}(1)=13$,
and both $\rho$ and $1-\rho$ have norm $-1$.
\end{proof}

Up to sign, the three numbers $T_j/\sqrt{R_{13}}$ are the entries of
the Fricke matrix of \cite{FrickeCompanion}. Appendix~\ref{app:fricke}
recalls this interpretation.

\subsection{The unit equation}
A unit in $K$ has norm $\pm1$, so \eqref{eq:T} rules out
$\ell=1$. For $\ell=2$ the key observation is that dividing by either
summand in \eqref{eq:unitsum} gives the same absolute norm condition.

\begin{lemma}\label{lem:ratio}
If $z\in\mathcal O_K^\times$, $z>0$ and $|\N_{K/\QQ}(1+z)|=13$, then
\[
 \min(z,z^{-1})\in\{\rho^2\sigma,\rho^7\sigma^2\}.
\]
\end{lemma}
\begin{proof}
Write $\N=\N_{K/\QQ}$. A positive rational unit is $1$, for which
$\N(2)=8$. Thus $z$ generates $K$. The unique prime over $13$ divides
$1+z$ and is invariant under every automorphism of $K$. Consequently
all three conjugates of $z$ are congruent to $-1$ at this prime, so
\[
 \N(z)=-1,\qquad t=\Tr_{K/\QQ}(z)\equiv-3\pmod{13}.
\]
Here the norm is $\pm1$ and its residue determines the sign.
Inverting $z$ reverses the sign of $\N(1+z)$. Choose the orientation
with $\N(1+z)=13$ and use $t$ for its trace. The minimal polynomial is
\[
 g_t(X)=X^3-tX^2+(13-t)X+1.
\]
Its discriminant is a square since $K$ is cyclic cubic. Expansion gives
\begin{equation}\label{eq:disc}
 \Delta(g_t)=(t^2-9t-25)^2+1344t-9440.
\end{equation}
For $|t|\geq700$ put $B=t^2-9t-25$. Then
\[
 0<|1344t-9440|\leq1344|t|+9440<2B-1.
\]
This puts $\Delta(g_t)$ strictly between consecutive squares.
There remain the $108$ integers $t\equiv-3\pmod{13}$ with $|t|<700$.
Direct evaluation of \eqref{eq:disc} shows that $\Delta(g_t)$ is a
square for exactly one of them, namely $t=10$, where
$\Delta(g_{10})=65^2$.
Reduction modulo $f_{13}$ gives $g_{10}(u)=g_{10}(v^{-1})=0$,
using $u=2\rho^2-9\rho+6$ and $v^{-1}=-3\rho^2+10\rho+4$.
Since $0<u,v<1$, these are distinct positive roots. The third root
is negative because the product of all three roots is $-1$. This proves the assertion.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:shifts}}
For $\ell=2$ take $z=u_2/u_1$. By \eqref{eq:unitsum} and
Proposition~\ref{prop:targets}, $|\N_{K/\QQ}(1+z)|=13$.
The smaller amplitude divided by the larger is therefore $w=u$ or
$w=v$ by Lemma~\ref{lem:ratio}. In decreasing order the amplitudes are
$T_j/(1+w)$ and $wT_j/(1+w)$. Since $T_0=1+u=\rho^{-1}(1+v)$,
$T_1=\rho T_0$ and $T_2=\rho^4\sigma T_0$, each is an explicit monomial
in $\rho,\sigma$. Lemma~\ref{lem:saddle} makes its rational exponents
unique. This gives the index pairs in Table~\ref{tab:shifts}. We use
$F_{\mathbf a}=F_{a,b}$ for a shift pair $\mathbf a=(a,b)$.

\begin{table}[H]
\caption{Possible linear terms and constant shifts. Each of the last
two columns gives the forced shift $d$ followed by the first degree
of disagreement. A dash means agreement through degree six.}\label{tab:shifts}
\centering
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}cccccc@{}}\toprule
Product & $w$ & $\mathbf a$ & $\mathbf a'$ & $F_{\mathbf a}+q^dF_{\mathbf a'}$ & $F_{\mathbf a'}+q^dF_{\mathbf a}$\\\midrule
$P_0$ & $u$ & $(0,0)$ & $(2,13)$ & $1,\text{--}$ & $1,2$\\
      & $v$ & $(-1,0)$ & $(6,26)$ & $5,\text{--}$ & $1,5$\\
$P_1$ & $u$ & $(1,0)$ & $(3,13)$ & $2,6$ & $2,3$\\
      & $v$ & $(0,0)$ & $(7,26)$ & $6,\text{--}$ & $2,3$\\
$P_2$ & $u$ & $(4,13)$ & $(6,26)$ & $4,\text{--}$ & $4,6$\\
      & $v$ & $(3,13)$ & $(10,39)$ & $4,5$ & $4,6$\\\bottomrule
\end{tabular}
\end{table}

Each listed series begins with $1$. By positivity and the constant
term of $P_j$, one of the two shifts is zero and the other is a
positive integer $d$. In the order $F_{\mathbf a}+q^dF_{\mathbf a'}$,
the first nonzero coefficient of $P_j-F_{\mathbf a}$ forces $d$. Every entry in the last two
columns can be read off from
\[
 F_{a,b}=1+\frac{q^{2+a}}{1-q}
          +\frac{q^{8+2a}}{(1-q)(1-q^2)}+O(q^7)
\]
for the indicated pairs, since only $s=0$, $r\leq2$ can contribute.
The product coefficient lists in degrees zero through six are
\[
 (1,1,1,1,1,2,2),\qquad(1,0,1,1,1,1,2),\qquad(1,0,0,0,1,0,1).
\]
The four surviving expressions are exactly those in
Theorem~\ref{thm:shifts}. Finally, cancelling $1-q^r$ and replacing
$r$ by $r+1$ gives
\begin{equation}\label{eq:contiguous}
 F_{a,b}-F_{a+1,b}=q^{a+2}F_{a+4,b+13}.
\end{equation}
Apply \eqref{eq:contiguous} first at $(-1,0)$ and then at $(2,13)$.
Eliminating $F_{3,13}$ yields
$F_{-1,0}+q^5F_{6,26}=F_{0,0}+qF_{2,13}$.
This is also the last assertion of Theorem~\ref{thm:all}(2).
The proof of Theorem~\ref{thm:shifts} is complete.\hfill$\square$

\section{The three identities}\label{sec:evidence}

This section does not use the proof of Theorem~\ref{thm:products} in
\cite{ThreeIdentities}. It establishes directly two properties of the
sum sides that the identities require.
The following dependence is proved in \cite[Section~6]{DilogFricke}.
We include the short proof.

\begin{proposition}\label{prop:dependencies}
Let $H_0,H_1,H_2$ denote the sum sides of
\eqref{eq:conj0}--\eqref{eq:conj2}, respectively. Then
$H_0=H_1+qH_2$. Hence any two of the three identities imply the third.
\end{proposition}
\begin{proof}
Adding \eqref{eq:contiguous} at $(2,13)$ and $(3,13)$ gives
\[
 F_{2,13}-F_{4,13}=q^4F_{6,26}+q^5F_{7,26}.
\]
Multiplication by $q$ gives the asserted relation. The last statement
also uses the product relation
\begin{equation}\label{eq:productrelation}
 P_0=P_1+qP_2
\end{equation}
of \cite[Lemma~2.1]{FrickeCompanion}. To verify it, put
$\theta(z)=(z,q^{13}/z;q^{13})_\infty$. Then
$\theta(q^n)=\theta(q^{13-n})$ and
\[
 1/P_0=\theta(q)\theta(q^5),\qquad 1/P_1=\theta(q^2)\theta(q^3),\qquad
 1/P_2=\theta(q^4)\theta(q^6).
\]
Weierstrass's three-term relation
\cite[Exercise~2.16(i)]{GasperRahman}, in base $q^{13}$, states that
\[
 \theta(x\lambda)\theta(x/\lambda)\theta(\mu\nu)\theta(\mu/\nu)
 -\theta(x\nu)\theta(x/\nu)\theta(\lambda\mu)\theta(\mu/\lambda)
 =\frac\mu\lambda\,
 \theta(x\mu)\theta(x/\mu)\theta(\lambda\nu)\theta(\lambda/\nu).
\]
At $(x,\lambda,\mu,\nu)=(q^5,q^2,q^3,q)$ it becomes
\[
 \theta(q^2)\theta(q^3)\theta(q^4)\theta(q^6)
 -\theta(q)\theta(q^5)\theta(q^4)\theta(q^6)
 =q\,\theta(q)\theta(q^5)\theta(q^2)\theta(q^3).
\]
Multiplication by $P_0P_1P_2$ gives \eqref{eq:productrelation}.
\end{proof}

\subsection*{Cancellation of the first two radial corrections}
The distinction between a single series and a sum of two series also
appears in the radial corrections. Suppose that
$F(e^{-\varepsilon})$ is a positive constant times
$e^{\Lambda/\varepsilon}(1+\lambda\varepsilon+O(\varepsilon^2))$.
If $q^cF$ is a
modular function of weight zero for some $c\in\QQ$, then its expansion
at the cusp zero has only exponentially small corrections. Hence
$\lambda=c$ is rational, and all higher coefficients of
$\log(q^cF)$ vanish \cite{Mizuno,VlasenkoZwegers}. For a sum of two
series the second and third coefficients are given in
\cite[Proposition~3.3]{DilogFricke}. We treat the first two orders.
In the normalization of \eqref{eq:asym} define $\beta_{a,b}$ by
\[
 F_{a,b}(e^{-\varepsilon})
 =\frac{\rho^a\sigma^{b/13}}{\sqrt{R_{13}}}
  e^{\Lambda/\varepsilon}
  \big(1+\beta_{a,b}\varepsilon+O(\varepsilon^2)\big).
\]

\begin{proposition}\label{prop:first}
All five series in Theorem~\ref{thm:products} have irrational
$\beta_{a,b}$. Their three combinations satisfy
\[
 H_j(e^{-\varepsilon})=
 \frac{T_j}{\sqrt{R_{13}}}e^{\Lambda/\varepsilon}
 \big(1+\lambda_j\varepsilon+O(\varepsilon^2)\big),
 \qquad (\lambda_0,\lambda_1,\lambda_2)=(-1/6,-1/6,5/6).
\]
These are precisely the first corrections of $P_0,P_1,P_2$.
Moreover the coefficient of $\varepsilon^2$ in each of
$\log H_j(e^{-\varepsilon})$ and $\log P_j(e^{-\varepsilon})$ is zero.
\end{proposition}
\begin{proof}
Let $\gamma_{a,b}$ denote the coefficient of $\varepsilon^2$ in
$\log F_{a,b}(e^{-\varepsilon})$. Applying \eqref{eq:second} with
$(p,k)=(13,4)$ and reducing modulo $f_{13}$ gives
\[
\begin{array}{crr}
\toprule
 (a,b)&78\beta_{a,b}&338\gamma_{a,b}\\\midrule
 (0,0)& -30\rho^2+120\rho-73&-136\rho^2+569\rho-322\\
 (2,13)& -30\rho+65&-25\rho^2-61\rho\\
 (7,26)& 30\rho^2-90\rho+395&161\rho^2-508\rho-272\\
 (4,13)& -42\rho^2+168\rho+23&-49(2\rho^2-9\rho+6)\\
 (6,26)& 42\rho^2-126\rho+335&49(3\rho^2-10\rho-4)\\\bottomrule
\end{array}
\]
The irrationality follows from $[K:\QQ]=3$. Taking the amplitude
ratios from Proposition~\ref{prop:targets}, we obtain
\[
 \lambda_0=\frac{\beta_{0,0}+u(\beta_{2,13}-1)}{1+u},\quad
 \lambda_1=\frac{\beta_{0,0}+v(\beta_{7,26}-6)}{1+v},\quad
 \lambda_2=\frac{\beta_{4,13}+u(\beta_{6,26}-4)}{1+u}.
\]
Substitution of $u=2\rho^2-9\rho+6$ and $v=-\rho^2+5\rho-3$
gives the stated values. On the product side
Lemma~\ref{lem:product} gives the first corrections
\[
 -\frac{13}{4}\sum_{a\in C_j}B_2\Bigl(\frac a{13}\Bigr)
 =-\frac16,\ -\frac16,\ \frac56\qquad(j=0,1,2)
\]
and no correction of higher order. This agrees with the Fricke law of
Appendix~\ref{app:fricke}, which gives a factor $q^{1/6}$ for both
$P_0$ and $P_1$ after removal of the leading exponential, and hence
a factor $q^{-5/6}$ for $P_2=q^{-1}(P_0-P_1)$.

Write $\beta_{\mathbf a}=\beta_{a,b}$ and
$\gamma_{\mathbf a}=\gamma_{a,b}$ for $\mathbf a=(a,b)$. For
$F_{\mathbf a}+q^dF_{\mathbf a'}$ with amplitude ratio $w$ the second
coefficient is
\[
 \frac{\gamma_{\mathbf a}+w\gamma_{\mathbf a'}}{1+w}
 +\frac{w(\beta_{\mathbf a'}-d-\beta_{\mathbf a})^2}{2(1+w)^2}.
\]
Substitute $(w,d)=(u,1),(v,6),(u,4)$ and the corresponding rows.
Each expression reduces to zero modulo $f_{13}$.
\end{proof}

Given Theorem~\ref{thm:products}, the agreement in
Proposition~\ref{prop:first} also follows from Lemma~\ref{lem:product}.
The proof above computes the sum side from \eqref{eq:second} alone,
and therefore gives a check of that formula at index $13$.

\begin{remark}[The series $F_{3,13}$]\label{rem:special}
For two quadratic systems the first correction alone excludes every
individual sum with rational shifts
\cite[Theorem~4.1 and Appendix~B]{DilogFricke}. This is not so at
index $13$. By \eqref{eq:second}, $\beta_{a,b}$ is a quadratic
polynomial in $(a,b)$ with coefficients in $K$. Write
$1014\,\beta_{a,b}=c_0+c_1\rho+c_2\rho^2$ with $c_i\in\QQ[a,b]$.
Reduction modulo $f_{13}$ gives
\begin{align*}
 c_1&=897a^2-546ab+78b^2+3003a-810b+1560,\\
 c_2&=-273a^2+156ab-21b^2-663a+177b-390.
\end{align*}
The combination
$7c_1+26c_2=-3(273a^2-78ab-1261a+356b-260)$ is linear in $b$ and does
not vanish when $39a=178$. Eliminating $b$ from $c_2=0$ leaves
\[
 (a-3)(351a^3-3159a^2-3276a+42080)=0,
\]
and the cubic factor has no root modulo $11$. Hence $\beta_{a,b}$ is
rational for exactly one rational pair, namely $(a,b)=(3,13)$, and
$\beta_{3,13}=77/78$. The leading constant of $F_{3,13}$ is
$\rho^3\sigma/\sqrt{R_{13}}=1/\sqrt{13}$, since reduction modulo
$f_{13}$ gives $R_{13}=13(\rho^3\sigma)^2$. The second logarithmic
coefficient from
\eqref{eq:second} is exactly $-8/169$. Thus
\[
 \log F_{3,13}(e^{-\varepsilon})
 =\frac{2\pi^2}{39\varepsilon}-\tfrac12\log13
    +\frac{77}{78}\varepsilon-\frac{8}{169}\varepsilon^2
    +O(\varepsilon^3).
\]
This gives a direct proof of the index-$13$ case of
\cite[Theorem~22.3]{DegreeThree}, since no $q^cF_{a,b}$ with $a,b,c\in\QQ$
is a weight-zero modular function meromorphic at the cusps.
\end{remark}

\section{One and two summands at arbitrary modulus}\label{sec:arbitrary}

To prove Theorem~\ref{thm:all} we combine a norm bound with two
radial corrections. Neither step requires a bound on $M$.

\subsection{Two necessary conditions}\label{sec:conditions}
In this section write $\mathbf a=(a,b)$ for a shift pair and use
$F_{\mathbf a}$ for $\Fp_{a,b}$ at either index. Define
$\beta_{\mathbf a},\gamma_{\mathbf a}$ by
\begin{equation}\label{eq:logseries}
 \log F_{\mathbf a}(e^{-\varepsilon})=\Lambda/\varepsilon+
 \log\!\big(x^ay^{b/p}/\sqrt{R_p}\big)
 +\beta_{\mathbf a}\varepsilon+\gamma_{\mathbf a}\varepsilon^2
 +O(\varepsilon^3).
\end{equation}
For a symmetric product the corresponding coefficients in its logarithm
are
\begin{equation}\label{eq:producttest}
 -\frac M4\sum_{a\in S} B_2(a/M)\in\QQ,\qquad 0,
\end{equation}
by Lemma~\ref{lem:product}. Equivalently, they are the residues at
$-1$ and $-2$ of the Mellin transform in Lemma~\ref{lem:symmetry}.
A common rational power of $q$ changes the first coefficient by a
rational number only. Hence, if \eqref{eq:identity} holds, the first
logarithmic correction of its right side is rational and the second
vanishes.

For one summand the conditions are $\beta_{\mathbf a}\in\QQ$ and
$\gamma_{\mathbf a}=0$. At index $13$ they are incompatible by
Remark~\ref{rem:special}. At index $31$ the first condition already
contradicts the integrality in Proposition~\ref{prop:amplitude}.
Indeed, write $22382\,\beta_{a,b}=c_0+c_1x+c_2x^2$ with
$c_i\in\QQ[a,b]$. By \eqref{eq:second} and reduction modulo $f_{31}$,
\begin{align*}
 c_1&=29419a^2-11222ab+1042b^2+154907a-28210b+162378,\\
 c_2&=-6882a^2+2542ab-229b^2-28830a+5239b-32116.
\end{align*}
The combination
$229c_1+1042c_2=-31(14003a^2-2546ab-175253a+32292b-119990)$ is linear
in $b$ and does not vanish when $1273a=16146$. Eliminating $b$ from
$c_2=0$ leaves
\[
 (3a-19)(1620529a^3-30790051a^2-202559760a+3789270004)=0,
\]
and the cubic factor has no root modulo $3$. Hence $\beta_{a,b}$ is
rational for exactly one rational pair, namely
$(a,b)=(19/3,124/3)$, which is not integral. There
$\beta_{a,b}=8806/3249$. This recovers
\cite[Proposition~4.3]{T31A}. The second coefficient at this pair is
$-1653155/3518667$, as in \cite[Lemma~4.4]{T31A}. As in
Remark~\ref{rem:special}, this gives a direct proof of the index-$31$
case of \cite[Theorem~22.3]{DegreeThree}.

\subsection{Possible ratios}\label{sec:ratios}
Let $p^*$ denote the prime that ramifies in $K_p$, so that $p^*=13$
for $p=13$ and $p^*=19$ for $p=31$. The field $K_p$ is cyclic cubic
and totally ramified at $p^*$. Indeed $f_p$ has discriminant
$(p^*)^2$, and $f_{13}(X+10)$ and $f_{31}(X+8)$ are Eisenstein at
$13$ and $19$, respectively.

We also use the classification of coincidences among the simplest
cubic fields. For an integer $m$ let $L_m$ denote the splitting field
of
\begin{equation}\label{eq:shanks}
 h_m(X)=X^3-mX^2-(m+3)X-1 .
\end{equation}
By a theorem of Okazaki, in the form of \cite[Theorem~1.4]{Hoshi}, if
$-1\leq m<n$ are integers with $L_m=L_n$, then
$m,n\in\{-1,0,1,2,3,5,12,54,66,1259,2389\}$, and the coincidences
among these values are
\[
 L_{-1}=L_5=L_{12}=L_{1259},\qquad L_0=L_3=L_{54},\qquad
 L_1=L_{66},\qquad L_2=L_{2389}.
\]
These four fields have conductors $7$, $9$, $13$ and $19$. We use
only the last two families: for an integer $t\geq-1$, the equality
$L_t=L_1$ holds only for $t\in\{1,66\}$, and $L_t=L_2$ holds only
for $t\in\{2,2389\}$.

\begin{lemma}\label{lem:ratiosall}
Suppose \eqref{eq:identity} holds with $S=-S$ and $\ell=2$.
After ordering the summands by decreasing amplitude, the ratio
$w=u_2/u_1$ is strictly less than one and is one of
\[
 x^{k-2}y,\qquad x^{2k-1}y^2,\qquad
 x^{k-1}y,\qquad x^py^{k-1}.
\]
\end{lemma}
\begin{proof}
For any $M$ take the totally real compositum
$E'=K_p\,\QQ(\zeta_M)^+$. We have $U^2\in E'$ and $u_i^p\in K_p$.
As in Lemma~\ref{lem:descent}, an embedding over $E'$ multiplies
each $u_i$ by a $p$th root of unity and sends $U$ to $\pm U$.
Positivity forces the multipliers to agree, and oddness of $p$
forces them to be one. Thus $u_i\in E'$. Each has only one possible
real conjugate over $K_p$, so $u_i\in K_p$ and $G_M(S)\in K_p$.

Use $\N=\N_{K_p/\QQ}$ and put $n=|\N(1+w)|=|\N(U)|$.
Since $G_M(S)$ is integral, $n^2$ divides $|\N(R_p)|$. By
\eqref{eq:reductions} this gives $n\in\{1,13\}$ or
$n\in\{1,19,361\}$, respectively. In particular $w\ne1$, since
$\N(2)=8$. As a positive rational unit would be one, $w$ generates $K_p$.

\smallskip\noindent\emph{Case $n>1$.}
The prime over $p^*$ divides $1+w$. All conjugates of $w$ thus reduce
to $-1$, giving $\N(w)=-1$. Choose $z=w$ or $w^{-1}$ with
$\N(1+z)=n$. Its trace $t$ is $-3$ modulo $p^*$, and its polynomial is
$g(X)=X^3-tX^2+(n-t)X+1$, as in Lemma~\ref{lem:ratio}.
The case $n=13$ is that lemma. In general, put
$B=t^2+(4-n)t+1-2n$. The square discriminant satisfies
\[
 \Delta(g)=B^2+8(n^2-1)t-4n^3-(1-2n)^2-27.
\]
For $|t|\geq6n^2$ and $n\geq13$ the absolute value of the correction
is nonzero and at most
$8n^2|t|+5n^3<2(t^2-n|t|-2n)-1\leq2B-1$, so that $\Delta(g)$ lies
strictly between consecutive squares. For $p=31$ there remain the
integers $t\equiv-3\pmod{19}$ with $|t|<6n^2$, for $n=19$ and for
$n=361$. There are $228$ and $82308$ of them, respectively. Direct
evaluation shows that $\Delta(g)$ is a square only for
$(n,t)=(19,16)$, where $\Delta(g)=133^2$. Reduction modulo $f_{31}$
gives
the two positive roots of $X^3-16X^2+3X+1$ as
$x^4y=3x^2-16x+11$ and $(x^{11}y^2)^{-1}=-4x^2+17x+5$.
Together with Lemma~\ref{lem:ratio} this gives the first two ratios.

\smallskip\noindent\emph{Case $n=1$.}
If $c$ is the reduction of $w$ at the prime over $p^*$, then
$c^3,(1+c)^3\in\{1,-1\}$ in $\mathbb F_{p^*}$. The possibilities for
$c$ are $3,9$ at $13$ and $7,11$ at $19$. Thus $\N(w)=1$ and
$\N(1+w)=-1$. The minimal polynomial of $w^{-1}$ is therefore the
polynomial $h_t$ of \eqref{eq:shanks} with $t=\Tr(w^{-1})$.
This polynomial has exactly one positive root by the rule of signs.
Since $w^{-1}>1$, we have $h_t(1)=-2t-3<0$, so $t\geq-1$.

Reducing modulo $f_p$ gives $h_i(x/(1-x))=h_j(y/(1-y))=0$, with
$(i,j)=(1,66)$ for $p=13$ and $(i,j)=(2,2389)$ for $p=31$.
The splitting field of $h_i$ is $K_p$, since $x/(1-x)$ generates
this cyclic cubic field. Thus $K_{13}=L_1$ and $K_{31}=L_2$. The same
holds for $h_t$, so that $L_t=K_p$. As $t\geq-1$, the classification
recalled before the lemma gives $t\in\{i,j\}$. Uniqueness of the
positive root and
\eqref{eq:complements} now give
$w=(1-x)/x=x^{k-1}y$ or $w=(1-y)/y=x^py^{k-1}$.
\end{proof}

\subsection{Eliminating the shifts}
Write the sum, apart from a common power of $q$, as
$F_{\mathbf a}+q^dF_{\mathbf a+\mathbf h}$, where $\mathbf a=(a,b)$
and $\mathbf h=(h,l)$. By Lemmas~\ref{lem:saddle}
and~\ref{lem:ratiosall}, $\mathbf h$ is determined by $w=x^hy^{l/p}$.
Set $\omega=w/(1+w)$ and
$\delta=\beta_{\mathbf a+\mathbf h}-\beta_{\mathbf a}-d$. Expanding the
logarithm of the sum gives the two coefficients
\begin{equation}\label{eq:pairtest}
 L=\beta_{\mathbf a}+\omega\delta,\qquad
 J=(1-\omega)\gamma_{\mathbf a}+\omega\gamma_{\mathbf a+\mathbf h}
   +\tfrac12\omega(1-\omega)\delta^2 .
\end{equation}
In particular $L\in\QQ$ and $J=0$ by \eqref{eq:producttest}.
The following elimination takes place over $\QQ$, with $a,b,d$
unrestricted rational variables.

Write $L=\sum_{i=0}^2 L_ix^i$ and $J=\sum_{i=0}^2 J_ix^i$ with
$L_i,J_i\in\QQ[a,b,d]$. The conditions are $L_1=L_2=0$ and
$J_0=J_1=J_2=0$. The variable $d$ enters $L$ only through the term
$-\omega d$. Since $w$ generates $K_p$, the number $\omega$ is
irrational, so its coordinate at $x$ or at $x^2$ in the basis
$1,x,x^2$ is nonzero. Hence $d$ occurs with a nonzero constant
coefficient in $L_2$ or in $L_1$.
Solve $L_2=0$ for $d$ if its coefficient of $d$ is nonzero, and
otherwise use $L_1=0$. Substitute this value of $d$ into the other
of these two equations and into $J_0,J_1,J_2$, and let $L^{*}$ denote
the resulting left side of the other equation.
In each row $L^{*}$ is quadratic in $a$ with constant nonzero leading
coefficient. Compute the monic polynomial
\[
 \psi_b=\gcd_{0\leq i\leq2}\operatorname{Res}_a(L^{*},J_i)\in\QQ[b].
\]
A common zero must have $\psi_b(b)=0$. At each root $b_0$ take the
monic gcd $\psi_a$ of $L^{*},J_0,J_1,J_2$ in $\QQ[a]$ after setting
$b=b_0$.
Table~\ref{tab:elim} gives the results. A dash indicates that no root remains.
\begin{table}[H]
\centering\small
\caption{Elimination using the first two logarithmic coefficients.}
\label{tab:elim}
\begin{tabular}{@{}ccccccl@{}}\toprule
$p$&$\mathbf h$&$\psi_b$&$b_0$&$\psi_a$&\multicolumn{2}{c}{Surviving $(a,b,d)$}\\\midrule
13&$(2,13)$&$b(b-13)$&0&$a$&$(0,0,1)$&\\
  &        &          &13&$a-4$&$(4,13,4)$&\\
13&$(7,26)$&$b^2$&0&$a(a+1)$&$(-1,0,5)$&$(0,0,6)$\\
13&$(3,13)$&$b-13$&13&$1$&--&\\
13&$(13,39)$&$1$&--&--&--&\\
31&$(4,31)$, $(11,62)$&$1$&--&--&--&\\
31&$(5,31)$, $(31,155)$&$1$&--&--&--&\\\bottomrule
\end{tabular}
\end{table}
For example, in the first row $L_2=0$ gives
\[
 26d=-91a^2+52ab+13a-7b^2-3b+26,\qquad
 -338L^{*}=338a^2-182ab+23b^2+13b .
\]
Appendix~\ref{app:quad-formula} gives the moment formula and an
interpolation procedure for reproducing every row. The accompanying
script also verifies the elimination by a lexicographic Gr\"obner basis.

In every surviving row $a\geq-1$, $b\geq0$ and $d>0$.
Both series $F_{\mathbf a}$ and $F_{\mathbf a+\mathbf h}$ have
constant term $1$ and no negative powers. Hence
$F_{\mathbf a}+q^dF_{\mathbf a+\mathbf h}$ starts with $1$, so the
common power of $q$ is zero. The four expressions are precisely
those in \eqref{eq:four}, and the first two of them agree by the last
step in the proof of Theorem~\ref{thm:shifts}. This completes the
proof of Theorem~\ref{thm:all}.\hfill$\square$

\subsection{Recovering a symmetric support}\label{sec:finite}
We now consider the product side. Symmetry reduces the number of
coefficients needed to recover a support of known modulus.
\begin{lemma}\label{lem:recover}
Let $S,T$ be symmetric sets of nonzero residue classes modulo $M>1$.
For every integer $N\geq0$,
\[
 P_{M,S}\equiv P_{M,T}\pmod{q^{N+1}}
 \quad\Longleftrightarrow\quad
 \mathbf1_S(n\bmod M)=\mathbf1_T(n\bmod M)\quad(1\leq n\leq N).
\]
In particular, agreement through degree $\lfloor M/2\rfloor$
implies $S=T$.
\end{lemma}
\begin{proof}
Factors indexed by $n>N$ are $1$ modulo $q^{N+1}$, which proves
the reverse implication. Conversely, at the least positive integer
$n$ where membership differs, all factors of smaller index agree.
Exactly one product contains $(1-q^n)^{-1}$, so its coefficient of
$q^n$ exceeds the other by one. Finally, every nonzero residue has a
representative up to sign in $[1,\lfloor M/2\rfloor]$.
\end{proof}

\begin{corollary}[Computer-assisted support bound]\label{cor:finite}
Suppose \eqref{eq:identity} holds with $p=13$, $\ell=2$ and $S=-S$.
Let $j$ be the row of Theorem~\ref{thm:shifts} containing the sum
specified by Theorem~\ref{thm:all}. Then $13\mid M$ and
\[
 n\bmod M\in S\quad\Longleftrightarrow\quad n\bmod13\in C_j
 \qquad(1\leq n\leq3000).
\]
If $M\leq6001$, then $S$ is the full inverse image of $C_j$ modulo $M$.
\end{corollary}
\begin{proof}
The density $|S|/M=4/13$ in \eqref{eq:amplitudeeq} gives $13\mid M$.
Let $T$ be the inverse image of $C_j$ under reduction modulo $13$.
Thus $P_{M,T}=P_j$, while $P_{M,S}=H_j$ by the hypothesis and
the equality of the two expressions in the first row of
Theorem~\ref{thm:shifts}. The finite calculation is
\begin{equation}\label{eq:finite}
 H_j\equiv P_j\pmod{q^{3001}}\qquad (j=0,1,2).
\end{equation}
It is an exact computation in $\ZZ[q]/(q^{3001})$. A term of $H_j$
with numerator $q^e$ has $e\geq2r^2+13rs+26s^2$, so only finitely many
pairs $(r,s)$ contribute. A factor $(1-q^m)^{-1}$ acts on a
coefficient array by the update $c_i\leftarrow c_i+c_{i-m}$, taken in
increasing order of $i$. The accompanying script
\texttt{check\_support.py} carries this out in integer arithmetic.

Lemma~\ref{lem:recover} now gives the asserted membership equivalence.
If $M\leq6001$, then $\lfloor M/2\rfloor\leq3000$, so $S=T$.
\end{proof}

This extends the comparison through degree $800$ in
\cite[Section~6.1]{DilogFricke}. In general, verification through
degree $N$ gives $M\leq 2N+1$ as the range of support recovery.
Corollary~\ref{cor:finite} does not use Theorem~\ref{thm:products}.
With that theorem the restriction on $M$ disappears, as we now show.

\subsection{The classification for at most two summands}\label{sec:classification}
We prove Corollary~\ref{cor:classification}. Suppose first that
$p=13$, that $13$ divides $M$ and that $S$ is the full inverse image of
$C_j$. Then $P_{M,S}=P_j$. By Theorem~\ref{thm:products} and the last
assertion of Theorem~\ref{thm:shifts}, every sum listed for $P_j$ in
Theorem~\ref{thm:shifts} equals $P_j$.

Conversely, suppose that \eqref{eq:identity} holds with $\ell\leq2$ and
$S=-S$. By Theorem~\ref{thm:all} we have $p=13$ and $\ell=2$, and up to
interchange of the summands the right side is one of the expressions
\eqref{eq:four}. These are the sums listed for $P_0$, $P_0$, $P_1$ and
$P_2$ in Theorem~\ref{thm:shifts}. By Theorem~\ref{thm:products} the
right side therefore equals $P_j$ for some $j$, so that $P_{M,S}=P_j$.
Let $\mathcal A$ be the set of positive integers $n$ with
$n\bmod M\in S$, and let $\mathcal B$ be the set of those with
$n\bmod13\in C_j$. Then
\[
 \prod_{n\in\mathcal A}(1-q^n)^{-1}=\prod_{n\in\mathcal B}(1-q^n)^{-1}.
\]
As in the proof of Lemma~\ref{lem:recover}, comparing the coefficients
at the least integer that lies in exactly one of the two sets shows
that $\mathcal A=\mathcal B$. The indicator function of this set has
the periods $M$ and $13$, hence also the period $\gcd(M,13)$. It is
not constant, so $13$ divides $M$. Consequently $S$ is the full
inverse image of $C_j$.\hfill$\square$

\appendix
\section{The first two corrections for two variables}\label{app:quad-formula}
We give the formula used in Sections~\ref{sec:evidence} and
\ref{sec:arbitrary}. The first-order case is also derived in
\cite[Appendix~B]{DilogFricke}. We use the Gaussian expansion of
\cite[Section~2]{Mizuno}, in the notation of
Section~\ref{sec:radial-action}. For the shift $(a,b)$ put
$d=(1,p)$, $(b_1,b_2)=(a,b)$ and $(z_1,z_2)=(x,y)$. Let $W$ be a
centered Gaussian vector with covariance $C$ given by
\[
 \xi_i=\frac{z_i}{1-z_i},\qquad
 C^{-1}=\operatorname{diag}(1,1/p)
 \left(\begin{pmatrix}k&1\\p&k\end{pmatrix}
 +\operatorname{diag}(\xi_1,\xi_2)\right).
\]
Here $\operatorname{diag}(\xi_1,\xi_2)$ is the matrix $\Xi$ of
Section~\ref{sec:radial-action}.
Substitute $\mathbf t=\mathbf t^{(0)}+\sqrt\varepsilon\,W$ about the
critical point $t_i^{(0)}=-\log z_i$. Put
$\mathcal D=-\xi(1+\xi)\,\partial/\partial\xi$ and
$\xi_{i,j}=(\mathcal D^j\xi)|_{\xi=\xi_i}$. These are derivatives in
the scaled variable $t_i$ since $\xi=(e^{t_i}-1)^{-1}$. For
$1\leq j\leq4$ define
\begin{align*}
 B_j(W)&=-\sum_{i=1}^2\left(
 \frac{\xi_{i,j}W_i^{j+2}}{d_i(j+2)!}
 +\frac{\xi_{i,j-1}W_i^j}{2j!}\right)+E_j(W),\\
 E_1&=-\sum_i\frac{b_iW_i}{d_i},\qquad
 E_2=-\sum_i d_i\left(\frac1{24}+\frac{\xi_i}{12}\right),\qquad
 E_j=-\sum_i\frac{d_i\xi_{i,j-2}W_i^{j-2}}{12(j-2)!}\quad(j=3,4).
\end{align*}
The first term comes from the action and the second from the
logarithm of the amplitude. To see the remaining terms, for
$z=e^{-t}$ and step $d$ expand the logarithm of the tail product
\[
 -\sum_{n\geq1}\frac{z^n}{n(e^{nd\varepsilon}-1)}
 =-\frac{\Li_2(z)}{d\varepsilon}
 -\tfrac12\log(1-z)-\frac{d\varepsilon}{12}\frac{z}{1-z}
 +O(\varepsilon^3)
\]
locally at $t>0$. The reciprocal infinite product contributes
$-d\varepsilon/24$ to the logarithm at first order, by the eta
transformation. Neither expansion has a term of order $\varepsilon^2$.
Thus after the Gaussian factor is removed, the logarithm of the
remaining integrand has coefficients $B_j$ in powers
$\varepsilon^{j/2}$ through $j=4$. Using the radial expansion of
\cite[Section~2]{Mizuno}, exponentiating and then taking the logarithm
of the expectation gives
\begin{align}
 \beta&=\mathbb E[B_2+B_1^2/2],\notag\\
 \gamma&=\mathbb E\!\left[B_4+B_1B_3+
 \tfrac12(B_2^2+B_1^2B_2)+B_1^4/24\right]-\tfrac12\beta^2 .
 \label{eq:second}
\end{align}
Only $B_1$ depends on the shifts. Hence $\beta$ has degree at most
two and $\gamma$ at most four in $a,b$. The homogeneous quartic
part of $\gamma$ vanishes by
$\mathbb E[X^4]=3\mathbb E[X^2]^2$ for the linear Gaussian form $X=E_1$.

To reproduce Table~\ref{tab:elim}, work modulo $f_p$, reducing all field elements to degree at most two.
For $i,j\geq0$ set $m_{ij}=\mathbb E(W_1^iW_2^j)$.
Start with $m_{00}=1$ and take entries with negative indices as zero.
For $i>0$ use
$m_{ij}=(i-1)C_{11}m_{i-2,j}+jC_{12}m_{i-1,j-1}$.
For $i=0$, $j>0$ use $m_{0j}=(j-1)C_{22}m_{0,j-2}$.
These recursions follow by Gaussian integration by parts. Evaluate \eqref{eq:second}
at $a,b\geq0$ integral with $a+b\leq3$ and interpolate in
$\binom ai\binom bj$ for $i+j\leq3$. Evaluation on this triangle
is unitriangular in order of total degree. This gives both polynomials
exactly for all shifts. Substitute them in \eqref{eq:pairtest}, reduce
the field coefficients once more and take the indicated resultants
and gcds. As an additional check on the interpolation, the script
verifies the two contiguous relations
\begin{align*}
 \Fp_{a,b}-\Fp_{a+1,b}&=q^{a+k/2}\Fp_{a+k,b+p},\\
 \Fp_{a,b}-\Fp_{a,b+p}&=q^{b+pk/2}\Fp_{a+p,b+pk}
\end{align*}
through second order as polynomial identities in $a,b$. These follow
directly by cancelling the last factor of the respective denominator.

\section{Complements}\label{app:complements}
The three subsections of this appendix are not used in the proofs of
Theorems~\ref{thm:all}, \ref{thm:support} and~\ref{thm:shifts}.

\subsection{The Fricke matrix}\label{app:fricke}
There is a second interpretation of \eqref{eq:T}, taken from
\cite[Sections~2.2 and~6.2]{DilogFricke}. Define
\[
 \alpha=\eta_1-\eta_2,\quad\beta=\eta_0-\eta_2,\quad
 \gamma=\eta_1-\eta_0,\qquad
 \mathbf H(\tau)=q^{-1/6}\binom{P_0(q)}{P_1(q)},\quad
 q=e^{2\pi i\tau},\quad\tau\in\HH.
\]
The transformation in \cite[Theorem~1.1]{FrickeCompanion} is
\[
 \mathbf H(-1/(13\tau))=S_{13}\mathbf H(\tau),\qquad
 S_{13}=\frac1{\sqrt{13}}\begin{pmatrix}\gamma&\beta\\
                                   \alpha&-\gamma\end{pmatrix},
 \qquad S_{13}^2=I .
\]
At $\tau=i\varepsilon/(2\pi)$ the transformed nome is
$e^{-4\pi^2/(13\varepsilon)}$. The two transformed products tend to one
and $S_{13}(1,1)^T=(\alpha,\beta)^T/\sqrt{13}$, because
$\alpha=\beta+\gamma$.
Using \eqref{eq:productrelation} gives
\[
 \lim_{\varepsilon\downarrow0} e^{-2\pi^2/(39\varepsilon)}
 (P_0,P_1,P_2)(e^{-\varepsilon})
 =\frac{(\alpha,\beta,\gamma)}{\sqrt{13}}
 =\frac{(T_0,T_1,T_2)}{\sqrt{R_{13}}}.
\]
The second equality is \cite[Proposition~6.3]{DilogFricke}. It also
follows from the product asymptotics in the proof of
Proposition~\ref{prop:amplitude}, since $T_j^2G_j=R_{13}$. The saddle
coordinates are recovered from the Fricke matrix as
$\rho=\beta/\alpha$ and $\sigma=\gamma\alpha^3/\beta^4$
\cite[Section~2.2]{DilogFricke}.
In particular the three sum sides have exactly the required
leading constants, independently of Theorem~\ref{thm:products} and of
any coefficient comparison.

\subsection{Composite moduli}\label{app:composite}
As noted in Remark~\ref{rem:composite}, Proposition~\ref{prop:amplitude}
and the first paragraph of the proof of Lemma~\ref{lem:descent} apply
to every modulus divisible by $13$. The following examples show that
the leading amplitude does not determine the support at composite
moduli.

At $M=39$ let $S$ consist of the twelve nonzero multiples of $3$.
Then $|S|/M=4/13$ and $G_{39}(S)=\prod_{c=1}^{12}(1-\zeta_{13}^c)=13$,
while reduction modulo $f_{13}$ gives $R_{13}=13(\rho^3\sigma)^2$.
Thus \eqref{eq:amplitudeeq} holds with the single unit
$U=\rho^3\sigma$. The series $F_{3,13}$ and the eta quotient
$P_{39,S}=(q^{39};q^{39})_\infty/(q^3;q^3)_\infty$ have the same
leading asymptotics. They differ already in the coefficient of $q^3$.

At $M=26$ we have $\zeta_{26}=-\zeta_{13}^{7}$, so that
\[
 1-\zeta_{26}^{2c}=1-\zeta_{13}^{c},\qquad
 1-\zeta_{26}^{a}=\frac{1-\zeta_{13}^{a}}{1-\zeta_{13}^{7a}}
 \quad(a\ \text{odd},\ 13\nmid a).
\]
For $S=\{\pm1,\pm6,\pm7,\pm10\}$ the factors with exponents $\pm7$
cancel and $\pm10\equiv\mp3$ modulo $13$, whence
$G_{26}(S)=G_{13}(C_0)$. This set is not the inverse image of a coset,
but it satisfies \eqref{eq:amplitudeeq} with the same $U=T_0$ as $C_0$
in Proposition~\ref{prop:targets}. The product
$P_{26,S}=1+q+q^2+q^3+q^4+q^5+2q^6+\cdots$ differs from $P_0$ in
degree five. For the two orders in each of the first two rows of
Table~\ref{tab:shifts}, recomputing the shift $d$ for this product
gives $1,1,7,1$, respectively. The first disagreements are in degrees
$5,2,13,6$.

One can count all supports passing the amplitude test at $M=26$.
A symmetric support of size eight consists of four pairs from
$\{\pm1\},\ldots,\{\pm12\}$. Express $G_{26}(S)$ as a product of
powers of $|1-\zeta_{13}^c|^2$, $1\leq c\leq6$. These six numbers
are multiplicatively independent by Section~\ref{sec:recover}.
Write $[a]=\min(a\bmod13,-a\bmod13)$ and let $e_i$ denote a standard
basis vector. A pair $\pm2c$ contributes $e_{[c]}$ to the exponent
vector and an odd pair $\pm a$ contributes $e_{[a]}-e_{[7a]}$.
Membership in $K$ requires equality of the entries on each pair
$(1,5),(2,3),(4,6)$. Moreover $v(G)=1-2v(U)$ with
$v(U)\in\frac13\ZZ_{\geq0}$ and $0\leq v(G)\leq8/12$, so $v(G)=1/3$.
Thus exactly two of the four pairs are even. Of the
$\binom62^2=225$ choices, fifteen have the required equalities.
If $n_0,n_1,n_2$ denote the three common entries then
$\sum_j n_j=1$ and $G=\prod_j G_{13}(C_j)^{n_j}$.
By Proposition~\ref{prop:targets} one can take
$U=\rho^{n_1}(1-\rho)^{n_2}T_0$, a sum of two unit monomials.
Only three choices are inverse images of cosets. Theorem~\ref{thm:all}
excludes one summand. For two summands, Lemma~\ref{lem:recover} and
the comparison through degree $13$ suffice to exclude the other
twelve choices, as in Corollary~\ref{cor:finite}.

\subsection{Index \texorpdfstring{$31$}{31} and the series
\texorpdfstring{$T_{31A}$}{T31A}}\label{app:T31A}
Theorem~\ref{thm:support}(1) leaves open the possibility of modular combinations of the series $F^{(31)}_{a,b}$. Let
$\mathcal G(q)=\sum_{n\geq0}q^{n^2}/(q;q)_n$ and
$\mathcal H(q)=\sum_{n\geq0}q^{n^2+n}/(q;q)_n$ be the Rogers--Ramanujan
functions. In the positive form of \cite[Proposition~5.2]{T31A},
the conjecture \cite[Conjecture~1.2]{T31A} asserts that
\begin{equation}\label{eq:T31A}
 F^{(31)}_{0,0}+q^2F^{(31)}_{5,31}+q^8F^{(31)}_{9,62}
 +q^9F^{(31)}_{11,62}
 \stackrel{?}{=}\mathcal H(q)\mathcal G(q^{31})
 -q^6\mathcal G(q)\mathcal H(q^{31}).
\end{equation}
The cube of the right side is $q$ times the McKay--Thompson series
$T_{31A}$ \cite[Section~3]{T31A}. Its expansion begins
$1+q^2+q^3+q^4+q^5+q^6+\cdots$. A product $P_{M,S}$ with this
beginning has the parts $2$ and $3$, so its coefficient of $q^6$ is at
least two. Hence the right side is not of the form $P_{M,S}$ for any
$M$ and $S$. By the Fricke invariance of $q^{-1/3}$ times the right side
\cite[Proposition~3.2]{T31A}, the right side equals
$e^{4\pi^2/(93\varepsilon)-\varepsilon/3}$ times
$1+O(e^{-\delta/\varepsilon})$ at $q=e^{-\varepsilon}$, with some
$\delta>0$. Its leading constant is therefore one. By \eqref{eq:asym}
the leading amplitudes on the left add up to
$(1+x^5y+x^9y^2+x^{11}y^2)/\sqrt{R_{31}}$. This sum equals one
\cite[Proposition~6.1]{T31A}. Equivalently, reduction modulo $f_{31}$
gives
\begin{equation}\label{eq:R31square}
 R_{31}=\bigl(1+x^5y+x^9y^2+x^{11}y^2\bigr)^2.
\end{equation}
Thus the analogue of \eqref{eq:amplitudeeq} holds for \eqref{eq:T31A}
with the cyclotomic factor replaced by $1$, and no prime above $31$
intervenes.
The next orders are consistent as well. By \eqref{eq:second}, the
logarithm of the left side of \eqref{eq:T31A} has the coefficients
$-1/3$ and $0$ at $\varepsilon$ and $\varepsilon^2$, as the right side
requires. Agreement through order $\varepsilon^6$ is verified in
\cite[Section~6.3]{T31A}.

\section*{Statements and declarations}
The author received no external funding and declares no conflict of
interest. The paper uses no empirical data. The finite checks are
specified in the text. The accompanying scripts reproduce the
algebraic calculations and the separate coefficient comparison in
Corollary~\ref{cor:finite}.

The earlier Fricke work \cite{FrickeCompanion} used Claude Fable~5.1
(Anthropic) and ChatGPT with the GPT-5.6 Sol model (OpenAI), as
disclosed there. ChatGPT (OpenAI) assisted with developing the
rigidity arguments, including the extension to arbitrary moduli,
the second-order calculation, verification code, literature comparison
and manuscript preparation.
Claude Fable~5.2 (Anthropic) was used for an independent recomputation
of the algebraic and coefficient claims in an earlier draft and for a
revision of that draft, including earlier versions of
Remark~\ref{rem:special} and of Appendices~\ref{app:composite}
and~\ref{app:T31A}. It was also used for a pre-submission review and
for the resulting revision, which added Lemma~\ref{lem:product},
Corollary~\ref{cor:classification}, the index-$31$ computation in Section~\ref{sec:conditions}, the explicit
theta relation in the proof of Proposition~\ref{prop:dependencies},
and the lists of new results and of inputs in the Introduction.
The author is responsible for the results, proofs and references.

\end{document}